\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Undecidability of Birational Equivalence in a Smooth Projective Family},pdfauthor={Sayed Barez},
  pdfsubject={Birational classification over the complex numbers and the halting problem}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Aff}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\calX}{\mathcal X}
\newcommand{\primes}{\mathcal P}
\newcommand{\bir}{\mathrel{\sim_{\mathrm{bir}}}}
\newcommand{\sbir}{\mathrel{\sim_{\mathrm{st.bir}}}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Bir}{Bir}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}

\title{Undecidability of Birational Equivalence\\in a Smooth Projective Family}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct a smooth projective family over an open subset of the affine line and a fixed fiber such that deciding whether another fiber is birational to it over $\mathbb C$ is complete for the computably enumerable sets. The input is one algebraic number. The same reduction works for stable birationality, and all complex fibers are diffeomorphic. A prime-degree isogeny encodes the input in a fixed system of projective equations. A valuation converts solubility of this system into rationality of a smooth intersection of quadrics over the function field of an abelian variety. The abelian base is intrinsic under stable birational maps. We also obtain undecidability for pairs given by rational equations and for a fixed existential sentence about the group of birational selfmaps.
\end{abstract}

\section{Introduction}\label{sec:intro}

Poonen \cite[\S12.4]{poonen} asks whether there is an algorithm to
decide if two given varieties are birationally equivalent. We consider
smooth projective varieties specified by equations with algebraic
coefficients and ask for birational equivalence over $\C$. Even when
one variety is fixed and the other varies in a smooth family of fixed
dimension, this problem encodes the halting problem.

Write $X\bir Y$ for birational equivalence and $X\sbir Y$ for stable
birational equivalence, meaning that $X\times\PP^a\bir Y\times\PP^b$
for some $a,b\ge0$. Let $\mathsf H\subseteq\N$ denote the indices of
programs that halt on empty input, in a fixed standard numbering.

\begin{thm}[A fixed target]\label{th:main}
There exist a nonempty open $U\subset\Aff^1_{\Q}$, a smooth projective
morphism $\calX\to U$ with geometrically integral fibers $X_s$, a point
$s_*\in U(\Qb)$ and a computable map $e\mapsto s_e\in U(\Qb)$ such that
\begin{equation}\label{eq:main}
 e\in\mathsf H
 \quad\Longleftrightarrow\quad X_{s_e}\bir X_{s_*}
 \quad\Longleftrightarrow\quad X_{s_e}\sbir X_{s_*}.
\end{equation}
Both predicates on the input $s\in U(\Qb)$ are complete for the
computably enumerable sets under many-one reductions. The equivalences
hold over $\Qb$ and over $\C$. All complex fibers are diffeomorphic.
\end{thm}

The target is birational to $A\times\PP^d$ for a fixed positive-dimensional
abelian variety $A/\Q$ and a fixed $d$. Every fiber has a dominant morphism
$f_s:X_s\to A$ whose generic fiber is a smooth geometrically rational
Fano complete intersection of quadrics. We prove, for all $s\in U(\Qb)$,
\begin{equation}\label{eq:classes}
 X_s\bir A\times\PP^d
 \quad\Longleftrightarrow\quad X_s\sbir A\times\PP^d
 \quad\Longleftrightarrow\quad
 \text{an abelian variety dominates }X_s .
\end{equation}
Domination means the existence of a dominant rational map. The dimension
of the abelian variety in the last condition is unrestricted.

\begin{thm}[Rational defining equations]\label{th:rational}
Given two smooth geometrically integral projective varieties defined
by equations over $\Q$, deciding whether their complex base changes
are birational is complete for the computably enumerable sets.
The same holds for stable birationality.
\end{thm}

Theorem~\ref{th:rational} allows the dimension to vary. The maps being
sought are over $\C$. In Theorem~\ref{th:main}, the dimension, family
and comparison fiber are all fixed. The input algebraic number can be
encoded by its minimal polynomial and an isolating region for the chosen
complex root.

\subsection{Background and method}

Truong \cite{truong} gives a decision procedure when the degree of a
birational map is bounded in advance. The reduction below excludes
any computable general bound of this kind even in our family.
For the related isomorphism problem, Ganz \cite{ganz} constructs a
family of iterated blowups whose complex fibers are all birational
to one product of K3 surfaces. A blowup leaves the function field
unchanged. Here the computation is recorded in the function field
of the generic fiber over $A$.

The arithmetic construction is inspired by Eisentr\"ager's work on
Hilbert's tenth problem over function fields \cite{eis}. The first
requirement is to express the entire computation by closed conditions
on projective varieties. The second is to vary an integer input
without increasing the degrees of these conditions. A conic detects
dependence of elliptic homomorphisms, and a cyclic isogeny supplies
a prime of unbounded size through one Legendre parameter.

Sections~\ref{sec:twist} and~\ref{sec:prime} give the arithmetic
construction. Section~\ref{sec:quadrics} uses a valuation to transfer
it to a smooth complete intersection. Sections~\ref{sec:base}
and~\ref{sec:effective} prove Theorem~\ref{th:main}.
Section~\ref{sec:domination} proves the last equivalence in
\eqref{eq:classes}, which permits descent of the defining equations
in Section~\ref{sec:rational}. Section~\ref{sec:groups} gives a fixed
sentence in the language of groups detecting the same birational
class. The group argument is independent of the proofs of
Theorems~\ref{th:main} and~\ref{th:rational}.

\section{A projective test for dependence}\label{sec:twist}

Let $k$ be an algebraically closed field of characteristic zero. We
will use $k=\Qb$ or $\C$, as well as an algebraic closure of the
generic parameter field. For $s\notin\{0,1,-2\}$ consider the
elliptic curves
\[
 E:\ y^2=g(x)=x^3-x+1,\qquad
 B=B_s:\ y^2=g_s(x)=x(x-1)(x-s).
\]
Since $j(E)=-6912/23$ is not an algebraic integer, integrality of
singular moduli gives $\End(E)=\Z$. Put
\[
 \begin{aligned}
 F&=k(t_1,t_2,t_3),\\
 L&=F\bigl(\sqrt{g(t_1)},\sqrt{g(t_2)},\sqrt{g_s(t_3)}\bigr)
       =k(E\times E\times B).
 \end{aligned}
\]
Let $P,Q,R$ be the three generic points given by the projections.
The three radicands have independent square classes in $F^\times/F^{\times2}$
as seen by taking a simple zero in each of
the separate variables. Thus $L/F$ has degree eight and the three
independent changes of sign generate its Galois group.

\subsection{Coordinates on quadratic twists}

Write $I_1=I_2=E$, $I_3=B$, $P_1=P$, $P_2=Q$, $P_3=R$, and
$g_E=g$, $g_B=g_s$. For $J=E$ or $B$ use the projective quadratic twist
\[
                      g_{I_i}(t_i)y^2=g_J(x)
\]
with its identity at infinity. Over $L$ it identifies with $J$ by
multiplying $y$ by the corresponding radical. Under this identification
the $F$-points of the twist are exactly
\begin{equation}\label{eq:twist}
             f(P_i)+T,\qquad f\in\Hom_k(I_i,J),\qquad T\in J[2](k).
\end{equation}

Indeed invariance under the other two sign changes places the point
over a purely transcendental extension of $k(I_i)$ in two variables.
Every rational map from a projective line to an elliptic curve is
constant by properness and Riemann--Hurwitz. Applying this to each
variable gives a point over $k(I_i)$. Its rational map $I_i\dashrightarrow J$
extends to a morphism, hence is a homomorphism followed by a translation.
Oddness under inversion on $I_i$ forces this translation to be by
a point of order dividing two. Conversely these are exactly the
required transformation rules. Doubling removes the translation and
gives all $2f(P_i)$, including the zero map.

\subsection{A conic that detects the dimension of the image}

Let $M,N$ be homomorphisms from $E^2\times B$ to elliptic curves
$J_1,J_2\in\{E,B\}$ and use the same letters for their generic values.
Take $T_E=(0,1)$ and $T_B=(0,0)$ and set
\[
              h_J(V)=x_J(V+T_J)+2\colon J\longrightarrow\PP^1 .
\]
The value at the identity is $2$. The zeros are simple because $-2$
is not a branch value of either $x$-map. Thus $h_{J_1}(M)$ and
$h_{J_2}(N)$ belong to $L^\times$ even when a homomorphism vanishes.
For a nonzero homomorphism this follows from surjectivity.

\begin{lem}\label{lem:conic}
The image of $(M,N)$ has dimension at most one if and only if the conic
\begin{equation}\label{eq:conic}
                  h_{J_1}(M)u^2+h_{J_2}(N)v^2=w^2
\end{equation}
has an $L$-point.
\end{lem}
\begin{proof}
If the image is a point, the conic is defined over $k$. If the image
is a curve, the coefficients lie in its function field. The usual
proof of Tsen's theorem suffices. On the smooth model of the curve,
allow the three unknown functions poles of order at most $D$ at
one point. By Riemann--Roch there are $3D+O(1)$ scalar unknowns.
Clearing the fixed poles of the coefficients gives at most $2D+O(1)$
homogeneous quadratic equations. For large $D$ these have a nontrivial
common zero over $k$ by the projective dimension theorem.

If the image has dimension two, the homomorphism to $J_1\times J_2$
is smooth and surjective. Choose a component of the inverse image
under $M$ of a simple zero of $h_{J_1}$. Its valuation assigns value
one to the first coefficient. The component is a translate of the
connected kernel of $M$, and $N$ restricts to a smooth surjection on
it by surjectivity of the joint differential. Thus the second
coefficient is a unit with nonsquare residue, since its restriction
has a simple zero. Scale a hypothetical solution so its three
coordinates have minimum valuation zero. Reduction forces $v,w$ to
have positive valuation. Then the term in $u$ has valuation one
and the other two have valuation at least two, a contradiction.
\end{proof}

\subsection{Closed conditions over the smaller field}

The elliptic group laws, doubling and the maps $h_J$ are everywhere
defined. For values $[a:b]$ and $[c:d]$ of the two functions impose
\[
                        ad\,u^2+bc\,v^2=bd\,w^2 .
\]
This is closed on the product with $\PP^2_L$. All tests below use
homomorphisms obtained from doubled twist points. At every $F$-point
of the twist variables, both numerators and denominators are nonzero
in $L$ by the choice of $h_J$. Thus homogenization adds no solutions
at such points.

To quantify the conic point over $L$ while working over $F$, use the
Weil restriction of $\PP^2_L$. After base change to $L$ this is the
product of eight conjugate planes. Impose the corresponding conjugate
closed conditions on this product. Its Segre embedding descends by
the semilinear permutation action on the tensor product of the eight
coordinate spaces. An invariant basis is obtained by $F$-linear
equations, and the closed equations descend in the same way. Equalities
of elliptic points are inverse images of diagonals under morphisms,
so their simultaneous conjugates also give closed conditions over $F$.

\section{Encoding a prime by one algebraic parameter}\label{sec:prime}

Fix a computable bijection $(e,j)\mapsto p(e,j)$ from $\N^2$ to
the positive primes and put
\[
                  \primes=\{p(e,j):e\in\mathsf H,\ j\in\N\}.
\]
This set is computably enumerable and each program has infinitely
many associated primes. By the Davis--Putnam--Robinson--Matiyasevich
theorem \cite[Theorem~8.1]{poonen} there is one fixed finite system
of additions, multiplications and integer constants whose integral
solutions project in a distinguished coordinate $m$ onto $\primes$.
Indeed one expands the Diophantine polynomial into a finite arithmetic
circuit, using sums of four squares for nonnegative unknowns if needed.
We use this theorem over the ordinary integers.

\subsection{The arithmetic operations}

Represent an integer variable by two doubled twist points $2a_1P$
and $2a_2Q$. The coefficients are integers by \eqref{eq:twist} and
$\End(E)=\Z$. Apply Lemma~\ref{lem:conic} to
\[
                      2(P+Q),\qquad 2a_1P+2a_2Q .
\]
The image has dimension at most one precisely when $a_1=a_2$.
Indeed an integral two-by-two matrix acting on $E^2$ is an isogeny
when its determinant is nonzero and has image of dimension at most
one otherwise. Write $a$ for the common integer. Additions and
constants are group-law equalities in the first coordinate. To impose
$c=ab$, apply the conic test to
\begin{equation}\label{eq:multiply}
                    2(aP+Q),\qquad 2(cP+bQ).
\end{equation}
The determinant of the coefficient rows before doubling is $ab-c$.
The notation $2aP$ describes a value supplied by a point on a twist.
All morphisms used to form \eqref{eq:multiply} have fixed formulas,
independent of the integer values.

\subsection{The isogeny condition}

Use two more twists to supply $2f(R)$ and $2g'(P)$ for homomorphisms
$f:B\to E$ and $g':E\to B$. Impose one further conic test on
\begin{equation}\label{eq:isog}
                        2(g'(P)+R),\qquad 2(mP+f(R)).
\end{equation}
It holds exactly when $f\circ g'=[m]_E$. In fact on the graph
$R=-g'(P)$ the first homomorphism vanishes and the second becomes
$2([m]-f\circ g')(P)$. If this is nonzero its image is $E$, forcing
the joint image to have dimension two. Conversely, if $f\circ g'=[m]$,
the second homomorphism is $f$ applied to the first.

Suppose now that there is a cyclic isogeny $\varphi:E\to B$ of prime
degree $p$. Composition with $\widehat\varphi$ embeds $\Hom(E,B)$
in $\End(E)=\Z$. The group is infinite cyclic and $\varphi$ generates
it, since the degree of a proper multiple would be divisible by a
nontrivial square. The reverse group is generated by
$\widehat\varphi$ by the same argument. Consequently
\[
       \{f\circ g':f\in\Hom(B,E),\ g'\in\Hom(E,B)\}
                          =\{[pu]_E:u\in\Z\}.
\]
The arithmetic circuit forces $m$ to be a positive prime. Hence
\eqref{eq:isog} forces $m=p$. Conversely $m=p$ is realized by
$\varphi$ and its dual.

\begin{prop}\label{prop:input}
Over a nonempty open of the $s$-line defined over $\Q$ there is a fixed
system of homogeneous quadrics
\begin{equation}\label{eq:original}
             q_{i,s}(z_1,\ldots,z_n)=0,\qquad 1\le i\le h ,
\end{equation}
with coefficients rational in $s,t_1,t_2,t_3$ over $\Q$, defining a
projective scheme $Z_s$ over $F$. For each $s$ in this open such that
$E$ admits a cyclic isogeny of prime degree $p$ to $B_s$,
\begin{equation}\label{eq:prime}
                    Z_s(F)\ne\varnothing\quad\Longleftrightarrow\quad
                    p\in\primes .
\end{equation}
\end{prop}
\begin{proof}
The preceding tests produce a projective scheme whose $F$-points
are precisely the data required for the circuit with its auxiliary
witnesses. All operations, including the descents of
Section~\ref{sec:twist}, can be performed over
$\Q(s,t_1,t_2,t_3)$ before specializing the parameter.

Embed this scheme in projective space and take a Veronese embedding
of sufficiently large degree $D_0$. Multiply each defining homogeneous
equation by all monomials bringing it to degree $2D_0$. At every
projective point at least one such monomial is nonzero. The resulting
equations are quadrics in the new coordinates, to which we add the
quadratic binomials defining the Veronese image. The construction
uses finitely many equations and identities. It spreads out after
excluding finitely many $s$ where coefficients or identities cannot
be specialized at the generic $(t_1,t_2,t_3)$. The result gives
\eqref{eq:original} and the two implications above give \eqref{eq:prime}.
No regularity assumption on $Z_s$ is needed.
\end{proof}

\section{A smooth intersection of quadrics}\label{sec:quadrics}

We now transfer the existence of an $F$-point on $Z_s$ to rationality
over the function field of a fixed abelian variety. Set $a=hn$ and
choose $r$ sufficiently large that
\begin{equation}\label{eq:sizes}
 \begin{gathered}
 r\ge\max\{a+h+2,\,2h+2,\,h^2+2h+1\},\qquad
 \ell=\lceil\log_2(h+r)\rceil,\\
 d=a+r-1-h>\ell+5 .
 \end{gathered}
\end{equation}
The last inequality will be used only in Section~\ref{sec:groups}.
It is compatible with the other conditions since $\ell$ grows
logarithmically. Put $A=E^{\ell+3}$ and $K=k(A)$.

\subsection{A valuation with residue field \texorpdfstring{$F$}{F}}

Use product regular parameters $x_0,\ldots,x_{\ell+2}$ at the identity
of $A$, for instance the coordinate $X/Y$ on each Weierstrass cubic.
Embed $F$ in $K$ and define additional elements by
\begin{equation}\label{eq:flag}
 t_i=\frac{x_{\ell-1+i}}{x_0}\ (1\le i\le3),\qquad
 u_1=x_0,\qquad u_j=\frac{x_{j-1}}{x_0}\ (2\le j\le\ell).
\end{equation}
First take the exceptional divisor valuation of the blowup at the
identity. In the $x_0$-chart its residue field is
$k(u_2,\ldots,u_\ell,t_1,t_2,t_3)$, writing the same letters for
residues. Successively take the $u_2,\ldots,u_\ell$ valuations in
the residue fields. The resulting valuation $v$ has lexicographically
ordered value group $\Z^\ell$, with $v(u_j)=e_j$, the standard basis
vectors. Its residue field is $F$, and the composite of the embedding
of $F$ in the valuation ring with reduction is the identity.

Choose $h+r$ distinct vectors in $\{0,1\}^\ell$. Label the corresponding
monomials $u_1^{\epsilon_1}\cdots u_\ell^{\epsilon_\ell}$ by
$b_1,\ldots,b_h,d_1,\ldots,d_r$. In $\PP^{a+r-1}_K$ take $h$ blocks
$Z_j$ of $n$ coordinates and $r$ further coordinates $W_\nu$.
Let $M_i(Z,W)$ be quadratic forms over $\Q$ whose monomials all
contain a $W$ coordinate. Define $V_s$ by
\begin{equation}\label{eq:transfer}
 H_{i,s}=\sum_{j=1}^h b_j q_{i,s}(Z_j)
         +\sum_{\nu=1}^r d_\nu W_\nu^2
         +u_1^3 M_i(Z,W)=0,\qquad 1\le i\le h .
\end{equation}

\begin{lem}[Reduction of a point]\label{lem:residue}
For every choice of the $M_i$, if $V_s(K)\ne\varnothing$ then
$Z_s(F)\ne\varnothing$.
\end{lem}
\begin{proof}
For a nonzero coordinate tuple representing a point put
$\mu_j=\min_\alpha v(Z_{j,\alpha})$ with $v(0)=+\infty$. Among
the finite entries of the list
\[
                  v(b_j)+2\mu_j,\qquad v(d_\nu)+2v(W_\nu)
\]
there is a unique minimum $\mu$, since the entries are distinct
modulo $2\Z^\ell$. If the minimum valuation of all individual
coordinates is $\eta$, then
\[
 \mu\le2\eta+(1,\ldots,1)< 2\eta+(3,0,\ldots,0).
\]
Every perturbation term has valuation at least the rightmost quantity.
All nonzero coefficients of the original quadrics have valuation zero.
If some $W_\nu$ attains the minimum in the list, its square term
cannot cancel in the first equation. Thus a block $j$ attains it.
Choose $\alpha$ realizing $\mu_j$, divide every equation by
$b_j Z_{j,\alpha}^2$, and reduce. The residue vector of
$Z_j/Z_{j,\alpha}$ has a coordinate equal to one and satisfies
\eqref{eq:original}.
\end{proof}

\subsection{Smoothness and rationality}

\begin{lem}\label{lem:plane}
One can choose the $M_i$ over $\Q$ once and shrink the parameter
open so that every $V_s$ is a smooth geometrically integral,
geometrically rational Fano complete intersection of dimension $d$.
For these choices
\begin{equation}\label{eq:plane}
 Z_s(F)\ne\varnothing\quad\Longrightarrow\quad
 V_s\text{ contains a }K\text{-linear }\PP^{h-1}
 \quad\Longrightarrow\quad V_s\text{ is }K\text{-rational}.
\end{equation}
\end{lem}
\begin{proof}
Work first over an algebraic closure of the function field of $A$
with generic parameter $s$. The coefficients of the $W$-dependent
quadratic terms vary freely because $u_1^3\ne0$. On $W\ne0$ they
supply arbitrary first jets. In a chart $W_\nu=1$ the monomials
$W_\nu$ times each coordinate give the constant and all affine linear
functions. At a fixed point, vanishing imposes $h$ conditions and
a drop in differential rank imposes another $a+r-h$. Their sum
exceeds the ambient dimension $a+r-1$.

On $W=0$ we impose the stronger condition
\[
          \operatorname{rank}
          \big(\partial_{W_\nu}H_{i,s}(Z,0)\big)_{i,\nu}=h
                       \qquad\text{for every } [Z]\in\PP^{a-1}.
\]
At a fixed $[Z]$ the matrix is arbitrary by varying the mixed terms.
Rank loss has codimension $r-h+1>a-1$ by \eqref{eq:sizes}.
Both bad incidences therefore have projections of smaller dimension
than the coefficient space. Rational tuples are Zariski dense over
every characteristic-zero extension, so a single rational tuple
avoids both closures. One can find such a tuple by elimination and
enumeration over $\Q$.

The projective dimension theorem gives nonemptiness. Full differential
rank gives smoothness of dimension $d$. Two geometric components of
this dimension would intersect since $a+r-1\ge2h$, contrary to
smoothness. Adjunction gives the Fano assertion since $a+r>2h$.
The rank and smoothness conditions persist after excluding finitely
many $s$. For instance, ideal identities certifying emptiness of
the bad loci over the generic field specialize away from finitely many
values where a denominator vanishes identically as a function on $A$.

Given a nonzero solution $z$ of \eqref{eq:original}, set
$Z_j=\lambda_j z$ and $W=0$. This gives the first implication
of \eqref{eq:plane}. Over an algebraic closure a plane of this
dimension exists even if the original system has no geometric point.
Restrict to the $W$ coordinates and choose $h$ common isotropic
vectors successively, each orthogonal to the preceding vectors for
all $h$ polar forms. After $j$ choices the next vector satisfies
at most $hj$ linear equations and $h$ quadrics. The common affine
cone has dimension at least $r-hj-h>j$ for $0\le j<h$, so we can
choose the next vector outside the existing span.

Finally project away from any such plane. Write a vector as
$(\lambda,y)$ in the vector space of the plane and a complement.
The equations take the form
\[
                     M(y)\lambda+c(y)=0
\]
with $M(y)$ an $h\times h$ matrix of linear forms and $c(y)$ a
quadratic column. For every nonzero $\lambda$, smoothness at
$[\lambda:0]$ means that $y\mapsto M(y)\lambda$ is surjective.
If the complement has dimension $D$, the incidence of pairs
$([\lambda],y)$ with $M(y)\lambda=0$ has dimension
$(h-1)+D-h=D-1$. Thus $M(y)$ is generically invertible, and
$\lambda=-M(y)^{-1}c(y)$ gives a rational inverse to projection.
This works over the field of definition of the plane and gives
both geometric rationality and \eqref{eq:plane}.
\end{proof}

\section{The abelian base is intrinsic}\label{sec:base}

\subsection{A smooth projective model}

View \eqref{eq:transfer} as equations over the generic point of
$A\times\Aff^1_{\Q}$. Spread out the intersection on the open where
the coefficients are regular and the intersection is smooth of the
expected dimension. Take its projective closure over the base, keeping
the component dominating $A\times\Aff^1_{\Q}$, and take a projective
resolution in characteristic zero which is an isomorphism over the smooth
locus \cite{bm}. These constructions can all be made over $\Q$.

The geometric generic intersection is integral by Lemma~\ref{lem:plane}.
The function field of $A$ over the generic parameter field is regular
over that field. Adjoining the function field of the intersection
gives another regular extension, so the composite is regular.
The generic fiber over the parameter line is geometrically integral.
By generic smoothness and openness of geometric integrality in this
proper flat setting, after shrinking to a nonempty open $U$ we obtain
a smooth projective morphism $\calX\to U$ with geometrically integral
fibers. Shrink once more so that the smooth open of the original
intersection contains the generic point of $A$ in every remaining
fiber. This is possible because the image on the parameter line of
that open contains a nonempty open. Thus $X_s$ carries a dominant
morphism $f_s:X_s\to A$ with generic fiber $V_s$ for each $s\in U(k)$.
The complex family is a proper submersion over the connected curve
$U(\C)$, so its fibers are diffeomorphic by Ehresmann's theorem.

\subsection{Recovering a rational point from a birational map}

\begin{prop}\label{prop:base}
For every $s\in U(k)$ one has
\begin{equation}\label{eq:base}
 Z_s(F)\ne\varnothing
    \quad\Longleftrightarrow\quad X_s\bir A\times\PP^d
    \quad\Longleftrightarrow\quad X_s\sbir A\times\PP^d .
\end{equation}
\end{prop}
\begin{proof}
A point of $Z_s$ gives a $K$-rational generic fiber by
Lemma~\ref{lem:plane}, so $k(X_s)$ is a purely transcendental extension
of $k(A)$ of transcendence degree $d$. This proves the first
forward implication. The second follows by definition.

For the converse let
\[
             \varphi:X_s\times\PP^b\dashrightarrow A\times\PP^{d+b}
\]
be birational over $k$. We claim that it induces a birational selfmap
of $A$. Every rational map from a projective space to an abelian
variety is constant. Indeed, join two points of its domain by a line
and extend the restriction by properness. There are no nonconstant
maps from a projective line to an abelian variety, as is seen by
pulling back the invariant differentials spanning its cotangent bundle
in characteristic zero.

Both projections to $A$ have geometrically rational generic fibers.
The composite of $\varphi$ with the projection to $A$ is therefore
constant on the geometric generic fiber of the projection
$X_s\times\PP^b\to X_s\xrightarrow{f_s} A$. In function fields its pullback sends $k(A)$ to
elements algebraic over the copy of $K$ in $k(X_s\times\PP^b)$.
This copy is relatively algebraically closed by geometric integrality.
Applying the argument to $\varphi^{-1}$ gives the reverse inclusion,
so the two maps on the bases are inverse. The same argument applies
to birational selfmaps of $X_s\times\PP^b$.

After identifying the bases by the induced isomorphism of their
function fields, $V_s\times\PP^b$ is birational over $K$ to
$\PP^{d+b}_K$. The latter has a $K$-point in every nonempty open
because $K$ is infinite. Applying the inverse map and projecting off
$\PP^b$ gives a $K$-point of $V_s$. Lemma~\ref{lem:residue} now
gives an $F$-point of $Z_s$. The argument requires no compatibility
between the birational map and the valuation of \eqref{eq:flag}.
\end{proof}

\section{The effective reduction}\label{sec:effective}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For each positive prime $p$, compute a parameter $s(p)\in\Qb$ such
that $B_{s(p)}$ is cyclically $p$-isogenous to $E$. For example,
choose a nonzero point of $E[p]$ by solving its division equations,
take the quotient by its cyclic subgroup, and put the quotient in
Legendre form by ordering its nonzero two-torsion. Alternatively,
enumerate algebraic parameters and formulas for rational maps of
the two curves. The polynomial identities for the map, its value
at the origin and its degree are effectively testable. The finite
subgroup quotient guarantees termination. A single elliptic curve
cannot arise for two different primes, since each prime-degree
isogeny would generate the same infinite cyclic homomorphism
group, as proved in Section~\ref{sec:prime}.

For an input $e$, run through $j=0,1,\ldots$ until
$s(p(e,j))\in U$. Set $s_e$ equal to the first such value. Only
finitely many primes can be lost to the finite complement of $U$,
so this search terminates whether or not $e$ halts. The equations
of the family and of the excluded finite set are fixed rational
data and can be included in the reduction. Equations
\eqref{eq:prime} and \eqref{eq:base} give
\[
 \begin{aligned}
 e\in\mathsf H
   &\ \Longleftrightarrow\ p(e,j)\in\primes
     \ \Longleftrightarrow\ Z_{s_e}(F)\ne\varnothing\\
   &\ \Longleftrightarrow\ X_{s_e}\bir A\times\PP^d
     \ \Longleftrightarrow\ X_{s_e}\sbir A\times\PP^d .
 \end{aligned}
\]
Apply the construction to a fixed program that halts immediately to
obtain $s_*$. This proves \eqref{eq:main}.

For the upper bound, enumerate pairs of rational maps over $\Qb$ and
check by exact function-field arithmetic that they are defined on
dense opens and inverse there. For stable birationality dovetail this
search over all stabilization dimensions. A pair of inverse rational
maps over $\C$ between varieties defined over $\Qb$ also exists over
$\Qb$. Indeed, for the finite degrees of a given pair, existence is
expressed by polynomial equations and nonvanishing conditions over
$\Qb$ on its coefficients. Equivalently, spread out the maps and the
two identities and specialize at a closed point in the resulting
nonempty open. Thus both sets of inputs are computably enumerable.
The geometric assertions were proved in Section~\ref{sec:base}.
\end{proof}

Both answers occur on Zariski dense subsets of $U$. For a halting
program and a nonhalting program, separately, all but finitely many
of their associated primes supply distinct parameters with the
corresponding answer. The proof works on any smaller nonempty open
defined over $\Q$ upon choosing the comparison fiber there.

A computable upper bound on the degree of a birational witness for
every positive instance would yield a decision algorithm by bounded
birationality \cite{truong}. For stable birationality the analogous
conclusion concerns simultaneous bounds on the stabilization dimension
and the degree of the witness.

\section{Domination by abelian varieties}\label{sec:domination}

\begin{prop}\label{prop:domination}
For each $s\in U(k)$, some abelian variety dominates $X_s$ if and
only if $Z_s(F)\ne\varnothing$. The same criterion holds with $X_s$
replaced by $X_s^m\times\PP^j$ for any $m\ge1$ and $j\ge0$.
\end{prop}
\begin{proof}
If $X_s\bir A\times\PP^d$, then $A\times E^d$ dominates $X_s$ by
the $x$-coordinates on the elliptic factors and
$(\PP^1)^d\bir\PP^d$. Products and further projective spaces are
handled in the same way.

Conversely, by projection to a single factor it suffices to treat
a dominant rational map $C\dashrightarrow X_s$ from an abelian
variety $C$. Composing with $f_s$ gives a dominant rational map
$g:C\dashrightarrow A$. It extends to a morphism and is a translate
of a surjective homomorphism \cite[Theorem~3.1 and Corollary~3.6]{milne}.
In characteristic zero it is smooth.

The generic point of $C$ gives a point on $V_s$ over $k(C)$ for
the embedding $g^*:K\hookrightarrow k(C)$. Choose $c\in C(k)$ over
$0_A$. By smoothness the $g^*x_i$ are part of a regular system of
parameters at $c$. Complete them by $y_1,\ldots,y_b$. Repeat the
valuation construction of \eqref{eq:flag}, starting with the blowup
of $c$ and retaining the $y_j/g^*x_0$ as free residue variables.
The values of $g^*u_i$ are still $e_i$, and the final residue field
is $F(Y_1,\ldots,Y_b)$ with $Y_j$ the residue of $y_j/g^*x_0$.
The original $F$ maps isomorphically onto its indicated copy in this
residue field. The proof of Lemma~\ref{lem:residue} now gives a point
of $Z_s$ over $F(Y_1,\ldots,Y_b)$. Since $F$ is infinite we can
specialize the extra variables away from all denominators and the
vanishing locus of a chosen nonzero coordinate. This gives an
$F$-point.
\end{proof}

Combining Propositions~\ref{prop:base} and~\ref{prop:domination}
proves \eqref{eq:classes}. In particular a positive fiber, even after
a projective-space stabilization, cannot dominate a negative fiber.

\section{Rational equations and rationality over function fields}\label{sec:rational}

\begin{proof}[Proof of Theorem~\ref{th:rational}]
For the parameter $s=s_e$ of the reduction put $k_s=\Q(s)$. Form the
two Weil restrictions
\[
      \operatorname{Res}_{k_s/\Q}X_s,\qquad
      \operatorname{Res}_{k_s/\Q}(A\times\PP^d)_{k_s}.
\]
The tensor product embedding and Galois descent of
Section~\ref{sec:twist}, applied over a normal closure, give equations
effectively over $\Q$. After splitting the finite separable extension
the varieties become products of their conjugates. In particular they
are smooth, geometrically integral and projective.

All conjugates of $s$ lie in $U$ and encode the same prime, because
$E$ and the family are defined over $\Q$ and the isogeny degree is
preserved by conjugation. If $e$ halts, take the product of the
birational maps over the conjugates. Otherwise no single conjugate
of $X_s$ is dominated by an abelian variety, by
Proposition~\ref{prop:domination}. The product on the target side is
so dominated, even after stabilization. A stable birational equivalence
would give a dominant rational map to each factor of the first product,
a contradiction. The upper bounds follow from the enumeration in
Section~\ref{sec:effective}.
\end{proof}

The common dimension of these two varieties is
$[k_s:\Q](\dim A+d)$, which depends on the input. This argument
makes the equations rational while testing the maps over $\C$.

\begin{cor}\label{cor:function}
Over the fixed field $K_0=k(t_1,t_2,t_3,u_1,\ldots,u_\ell)$ for
$k=\Qb$ or $\C$, there is a fixed family of smooth geometrically
rational Fano complete intersections of quadrics for which the
following predicates on an algebraic parameter coincide and are
undecidable. They are existence of a $K_0$-point, containment of a
$K_0$-linear $\PP^{h-1}$, rationality, stable rationality and
unirationality over $K_0$.
\end{cor}
\begin{proof}
Use \eqref{eq:transfer} over $K_0$ with the successive $u_i$-adic
valuation. The elements in \eqref{eq:flag} are algebraically independent,
so this field embeds into $K$. Smoothness and the geometric rank
conditions descend under field extension. A $K_0$-point yields an
$F$-point of $Z_s$ by the valuation argument, hence a linear plane
and a birational parametrization over $K_0$ by \eqref{eq:plane}.
Stable rationality or unirationality gives a rational point over the
infinite field $K_0$. The prime reduction applies without change.
\end{proof}

Here the ground field is $K_0$. Over $\C$ every $X_s$ dominates
the positive-dimensional abelian variety $A$, so none is rational.

\section{A fixed sentence for the birational group}\label{sec:groups}

Fix $j\ge0$ and $k=\Qb$ or $\C$. Put
$\mathfrak B_s^{\,j}=\Bir_k(X_s\times\PP^j)$.
A universal Horn sentence asserts that a finite list of word
equalities implies another word equality for every assignment of the
variables. The identity is the only named element.

\begin{thm}\label{th:groups}
For each fixed $j\ge0$ there is a parameter-free existential group
sentence $\sigma_j$, the negation of a universal Horn sentence, for
which the following are equivalent on $U(\Qb)$.
\begin{enumerate}
 \item $X_s\sbir X_{s_*}$.
 \item $\mathfrak B_s^{\,j}$ and $\mathfrak B_{s_*}^{\,j}$ are
 isomorphic as abstract groups.
 \item They have the same first-order theory.
 \item They satisfy the same universal Horn sentences.
 \item $\mathfrak B_s^{\,j}$ satisfies $\sigma_j$.
\end{enumerate}
Each predicate on the algebraic parameter $s$ is complete for the
computably enumerable sets.
\end{thm}

The input remains a parameter of the family. No presentation of its
birational group is required. Put $b=\dim A=\ell+3$, $n=d+j$,
$N=n+1$ and $\Gamma=\SL_N(\Z)$. By \eqref{eq:sizes}, $n>b+2$.

\subsection{The action on the base}

The factorization in Proposition~\ref{prop:base} gives a homomorphism
\[
 \rho:\mathfrak B_s^{\,j}\longrightarrow\Aut_k(A)
               = A(k)\rtimes\GL_b(\Z),\qquad
 \ker\rho=\Bir_K(V_s\times\PP^j).
\]
Indeed a birational selfmap of $A$ and its inverse extend to
morphisms by \cite[Theorem~3.1]{milne}, and $\End(E)=\Z$.
The assertion on the kernel follows by restriction to the generic
fiber and the description by function fields.

\begin{lem}\label{lem:action}
Every homomorphism $\Gamma\to\mathfrak B_s^{\,j}$ acts trivially on $A$.
\end{lem}
\begin{proof}
Consider first a homomorphism to $\GL_b(\Z)$. The determinant-one
diagonal sign group has rank $N-1$ over $\F_2$. Its image has rank
at most $b$, since commuting involutions are simultaneously diagonalizable
over $\Q$. Its kernel has rank at least two, so it contains a noncentral
sign matrix. Conjugation by this matrix inverts some elementary
transvection $e_{uv}=1+E_{uv}$. Hence the image of $e_{uv}^2$ is
trivial. Signed permutations of determinant one give this for every
elementary transvection.

The commuting first-row transvections therefore have image factoring
through the row space $\F_2^{N-1}$. This image again has rank at most
$b$, so the kernel in the row space is nonzero. It is invariant under
the lower right $\SL_{N-1}(\Z)$, which reduces onto
$\SL_{N-1}(\F_2)$ and acts transitively on the nonzero row vectors.
Thus the whole first row maps trivially. Conjugation gives the same for
the other generators. The remaining image in $A(k)$ is trivial because
$\Gamma$ is perfect, by the elementary commutator relations.
\end{proof}

\subsection{An existential sentence}

Use the finite presentation of $\Gamma$ by elementary generators
\cite[Theorem~7]{sury}. With $[x,y]=xyx^{-1}y^{-1}$ its relations
on the variables $x_{ij}$, $1\le i\ne j\le N$, are
\begin{align*}
 [x_{ij},x_{jk}]&=x_{ik} &&(i,j,k\text{ distinct}),\\
 [x_{ij},x_{kl}]&=1 &&(j\ne k,\ i\ne l),\\
 (x_{12}x_{21}^{-1}x_{12})^4&=1 .
\end{align*}
Choose a Jordan bound $H$ for finite subgroups of the birational
groups of rationally connected $n$-folds in characteristic zero
\cite[Corollary~1.5]{birkar}. The sentence $\sigma_j$ asks for
an assignment satisfying these relations and
\begin{equation}\label{eq:word}
                    [x_{12}^{H!},x_{23}^{H!}]\ne1 .
\end{equation}
Only one value of $H$ is needed for each fixed $j$. Existence of
the sentence does not require computing Jordan bounds as the
dimension varies.

The usual action on $\PP^n$ satisfies the sentence, since the
commutator in \eqref{eq:word} is a nontrivial transvection.
Conversely, by Lemma~\ref{lem:action} a solution on the total space
gives an action on $W=V_s\times\PP^j$ over $K$. This variety is
geometrically rational by Lemma~\ref{lem:plane}. If the image were
finite, after base change to an algebraic closure it would have an
abelian subgroup of index at most $H$. Every $H!$-th power lies in
that subgroup, by the action on its cosets. This contradicts
\eqref{eq:word}. The action on $W$ has infinite image.

\subsection{Descent of the projective action}

\begin{lem}\label{lem:descent}
Let $W$ be a smooth geometrically integral projective variety of
dimension $N-1$ over a characteristic-zero field $K$. If $N\ge3$
and $\SL_N(\Z)$ acts by $K$-birational maps of $W$ with infinite
image, then $W$ is $K$-rational.
\end{lem}
\begin{proof}
Descend equations of $W$ and the generator maps with their inverses
to a finitely generated subfield $K_1\subset K$ and embed $K_1$ into
$\C$. Faithful base change preserves the kernel of the action.
By Cantat and Xie \cite[Corollary~7.5]{cx} the action over $\C$ is
birationally conjugate to a projective linear action on $\PP^{N-1}$.
To descend a conjugating map, we first fix the ordered list of
projective generators up to one simultaneous conjugation and passage
to common powers.

Let $a_{ij}\in\PGL_N(\C)$ be the images of the elementary generators.
For a third index $k$ write $a_{ij}=[a_{ik},a_{kj}]$. This commutator
commutes with both entries in the projective group. Lift the two
entries to $A_1,A_2\in\SL_N(\C)$. Their commutator $C_0$ commutes
with each lift up to a central $N$-th root of unity. In particular
it commutes with their $N$-th powers. The commutator
$[A_1^N,A_2^N]$ projects to $a_{ij}^{N^2}$ and differs from
$C_0^{N^2}$ by a scalar. It therefore commutes with both powers.
On each of its generalized eigenspaces the two powers restrict to
automorphisms, so the determinant of their commutator there is one.
Each eigenvalue is a root of unity.

It follows that for a common positive integer $q$, every $a_{ij}^q$
has a unique unipotent lift $U_{ij}$. Put
$D_{ij}=q^{-1}\log U_{ij}$. The one-parameter groups
$\exp(tD_{ij})$ satisfy the elementary relations with parameters.
For example
\[
 [\exp(tD_{ij}),\exp(uD_{jk})]=\exp(tuD_{ik})
\]
for distinct indices. Indeed the identity holds projectively on the
Zariski dense grid $(q\Z)^2$. The matrices are polynomial in the
parameters and any central discrepancy in $\SL_N$ is constant, hence
trivial by evaluation at zero. The other commuting relations follow
in the same way. Differentiation gives
\[
 [D_{ij},D_{jk}]=D_{ik},\qquad
 [D_{ij},D_{kl}]=0\quad(j\ne k,\ i\ne l),
\]
with distinct indices in the first relation.

Together with $H_{ij}=[D_{ij},D_{ji}]$ these are the brackets of
$\mathfrak{sl}_N$. In detail, Jacobi with a third index gives
$H_{ij}=H_{ik}+H_{kj}$ and
\[
 [H_{ij},D_{ab}]
       =(\delta_{ia}-\delta_{ja}-\delta_{ib}+\delta_{jb})D_{ab},
\]
using a third index to express the opposite roots as brackets.
Jacobi then gives $[H_{ij},H_{ab}]=0$. Hence the assignments
$E_{ij}\mapsto D_{ij}$ define a Lie endomorphism of
$\mathfrak{sl}_N(\C)$. It is nonzero because an infinite-image
action of $\SL_N(\Z)$ has finite central kernel by the normal
subgroup theorem, as in \cite[proof of Corollary~7.5]{cx}.
By simplicity it is an automorphism. The classification of
automorphisms of $\mathfrak{sl}_N$ gives conjugation or conjugation
composed with negative transpose. Exponentiating, one simultaneous
change of projective coordinates makes the ordered list of $q$-th
powers standard or inverse-transpose. Both lists are defined over $\Q$.

For either fixed list the birational conjugator is unique. Indeed a
birational selfmap commuting with all translations by $q$ in the
standard affine chart differs from the identity by a constant vector.
Each coordinate of the difference is a rational function periodic in
each variable and hence constant in characteristic zero. The elementary
shears with coefficient $q$ force the constant vector to vanish. The
inverse-transpose list generates the same subgroup.

For the chosen list the existence of the conjugator and its inverse
of the degrees obtained over $\C$ is a finite system of polynomial
equations and nonvanishing conditions over $K_1$. Thus the maps exist
over $\overline{K_1}$. Uniqueness makes the conjugator invariant under
$\operatorname{Gal}(\overline{K_1}/K_1)$, so its rational functions
descend to $K_1$. Extending scalars to $K$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:groups}]
A solution of $\sigma_j$ yields an infinite action on $W$ in the
dimension of Lemma~\ref{lem:descent}. Its $K$-rationality supplies a
$K$-point and hence a $K$-point of $V_s$. Lemma~\ref{lem:residue}
and Proposition~\ref{prop:base} imply $X_s\bir X_{s_*}$.

Conversely stable birationality to $X_{s_*}$ implies birationality
by \eqref{eq:base}, hence isomorphism of the stabilized birational
groups. Isomorphic groups agree on all first-order sentences, in
particular the universal Horn sentences. The target satisfies
$\sigma_j$ by the standard projective action on the rational factor.
Agreement on universal Horn sentences therefore forces agreement on
$\sigma_j$ by taking its negation. This proves the equivalences.
Completeness follows from Theorem~\ref{th:main}.
\end{proof}

\end{document}